\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\Q}{\mathcal Q}
\newcommand{\G}{\mathcal G}
\newcommand{\Lib}{\mathcal L}
\newcommand{\Net}{\mathcal N}
\newcommand{\Pin}{\mathsf P}
\newcommand{\Hide}{\mathsf M}
\newcommand{\I}{\mathsf I}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\intr}{\operatorname{int}}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\cut}{\delta}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Eliminating Hidden Sites in Entropy Networks and Sharp Holographic Transfer Thresholds}}
\title{Eliminating Hidden Sites in Entropy Networks and Sharp Holographic Transfer Thresholds}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle

\begin{abstract}
An entropy table on a set of terminals and a hidden site induces two
tables on the terminals. One can attach the site to a fixed terminal,
or let each cut choose the cheaper side. We prove a criterion for
when the second operation preserves a system of inequalities imposed
on all groupings. At any graph facet that admits a quantum violation, the
test on quantum inputs reduces exactly to a finite test on symmetric
submodular functions. The key is a realization theorem for the entire
conditional entropy profile of one site. Every admissible real profile
is realized exactly by a finite-dimensional pure state.

For the static quantum extremal surface minimization rule, the full
system of holographic inequalities at a fixed party count transfers
from bulk to boundary exactly through four parties. We classify all
eight five-party facet types, prove transfer for Ingleton's inequality
and find a second threshold, at nine parties, in the cyclic family.
We also give a necessary and sufficient contraction criterion for
networks with arbitrary submodular interactions. It yields the sharp
cost of reproducing a shared bit from bounded-size interactions,
and an obstruction to deriving four-party quantum inequalities from
a five-party inequality by networks.
\end{abstract}

\section{Two ways to eliminate a site}

Suppose that every way of joining a hidden site to one of the visible
sites passes an entropy test. Can the test fail when the site may
choose its attachment separately for each question? In a network this
is the distinction between identifying vertices and minimizing a cut.
In quantum theory the second operation is accessible through a measurement
on many copies. The answer depends both on the test and on the number
of sites. We give an obstruction that uses a single hidden site, even
when the networks under consideration can be arbitrarily large.

On a finite label set $V$ let $\B(V)$ be the cone of functions $h$ on
$2^V$ with $h(\varnothing)=0$, $h(S)=h(V\setminus S)$ and
\[
 h(S)+h(T)\ \ge\ h(S\cap T)+h(S\cup T).
\]
We call these \emph{basic} tables. Symmetry gives nonnegativity and
the second uncrossing inequality
\begin{equation}\label{posi}
 h(S)+h(T)\ge h(S\setminus T)+h(T\setminus S).
\end{equation}
We write $h(X\mid Y)=h(XY)-h(Y)$, with juxtaposition denoting union,
and $\I(X:Y\mid Z)=h(XZ)+h(YZ)-h(Z)-h(XYZ)$ for disjoint sets.
We often suppress braces around singletons.

Let $\Q(V)$ be the closed cone generated by finite dimensional pure
quantum entropy tables on $V$. Let $\G(V)$ be the cone of terminal
minimum cut tables of finite undirected graphs with nonnegative
weights and terminals $V$. We use the pure convention throughout.
\emph{An $n$-party inequality has $n+1$ labels}, one of which purifies
the others. Thus $\G(V)$ is the static holographic entropy cone for
$|V|-1$ parties \cite{bao}. We have
\[
 \G(V)\subseteq\Q(V)\subseteq\B(V).
\]
The second inclusion is strong subadditivity. The first follows, for
example, from \cite{ww}, or from Section~\ref{operations} below.
Changing the logarithm base rescales all entries together.

Let $z\notin V$ and let $h$ be a table on $Vz$. Put
\begin{align}
 (\Pin_t h)(S)&=h(S)+\ind_{\{t\in S\}}\big(h(Sz)-h(S)\big),\label{pin}\\
 (\Hide_z h)(S)&=\min\{h(S),h(Sz)\},\qquad S\subseteq V.\label{hide}
\end{align}
We call these operations pinning and elimination. The datum controlling
their difference is the function
\[
 d_h(S)=h(Sz)-h(S).
\]
All dependence on the rest of the table disappears from
$\Pin_t h-\Hide_z h$. The possibilities for $d_h$ are the same in
$\B$ and in $\Q$. In fact, a finite family of explicit pure states
generates the entire cone of profiles.

\paragraph{Transfer.}
A grouping into labels $V$ assigns each input site to one member of
$V$ and sums no entropies. The new entropy of $S$ is the old entropy
of its inverse image. Empty groups are allowed. Take a polyhedral
cone $K$ on $V$ containing $\G(V)$. Give the bulk a pure entropy
table and assume every grouping into $V$ belongs to $K$. Attach
boundary terminals, add arbitrary graph cut costs and minimize over
the bulk bits for each boundary cut. We ask whether the resulting
table belongs to $K$. The same definition applies to basic bulk
tables. Section~\ref{transfer} gives the precise rule including
trivial boundary inputs.

\begin{theorem}[One additional site]\label{mainT}
Let $\ell\ge0$ be a facet of $\G(V)$ imposed in $K$ which fails
for some quantum table.
The following statements are equivalent.
\begin{enumerate}
\item There is a finite dimensional pure state on $Vz$ satisfying
all the grouping tests with $\ell(\Hide_z h)<0$.
\item There is a basic table on $Vz$ satisfying all the grouping
tests with $\ell(\Hide_z h)<0$.
\end{enumerate}
For preservation of the
\emph{whole system}, it suffices to test one elimination. If every
facet of $K$ either is such a graph facet or holds throughout $\B(V)$,
preservation for quantum bulk is equivalent to preservation for
basic bulk and is decidable by finitely many linear programs for
rational data.
\end{theorem}

\paragraph{Holographic entropy.}
Akers, Hern\'andez-Cuenca and Rath \cite[Sec.~5]{ahr} posed three
transfer questions for the quantum extremal surface prescription.
The strongest asks about a single graph-valid inequality. The next
asks about all holographic inequalities at a fixed party count. The
last allows an interval of boundary party counts starting at that
count. Throughout, the geometric prescription is static minimization
of area plus bulk entropy. We treat its finite network version exactly
and its spatial version at leading order, with an explicit uniform
error estimate.

\begin{theorem}[Sharp transfer thresholds]\label{mainH}
The full static holographic cone at $n$ parties transfers at the same
party count if and only if $n\le4$. In the numbering of
\cite[Table~1]{hc}, five-party orbits $1,2,3,4,8$ transfer even
individually under all groupings. Each of orbits $5,6,7$ fails even
with the entire five-party system imposed in the bulk. The cyclic
inequality at odd $n\ge3$ transfers for $n=3,5,7$ and fails under the
entire $n$-party system at every odd $n\ge9$.
\end{theorem}

In particular all three general transfer assertions fail. The
positive Ingleton result in Section~\ref{matching} answers the
related hypergraph question of \cite{ahr}. Our counterexamples need
only one freely varying bulk bit after pinning the other inputs.
No inference about the existence of a gravitational dual is used.

\paragraph{Local interactions.}
There is a second way to specify a class of networks. Prescribe the
allowed functions on individual hyperedges, add them with
nonnegative weights and minimize over the nonterminals. For this
problem we give a dual criterion in terms of a simultaneous contraction
of the convex extensions of all the allowed functions. One consequence
has a particularly simple form. Write $\overline g_j$ for the mean of
$g(S)$ over $j$-element subsets of an $m$-element terminal set.

\begin{theorem}[Sharp cost of a shared bit]\label{mainA}
Suppose $g$ is the terminal table of an arbitrary network of basic
interactions of arity at most $r$, where $3\le r\le m$. Then
\begin{align}
 \sum_{j\ne i}\I_g(i:j)&\le(r-1)g(i),\label{monog}\\
 \overline g_k&\ge
 \frac mr\left(1-\frac{\binom{k}{r}+\binom{m-k}{r}}{\binom mr}\right)
 \overline g_1,\qquad 1\le k<m.\label{average}
\end{align}
The constants are sharp simultaneously. The best multiplicative
distortion for representing the table equal to one on every
nontrivial cut is the factor in \eqref{average} at $k=\floor{m/2}$.
\end{theorem}

There is a strict hierarchy at every arity starting with three.
For example, even with unlimited auxiliaries, reducing an $m$-site
interaction to three-site interactions can cost a factor asymptotic
to $m/4$. The same obstruction applies to the quantum subclass.
The main step is a theorem for every linear inequality with only
singletons on its right. For these inequalities it suffices to test
one local interaction on the terminals.

\paragraph{Earlier work.}
Contractions for graph inequalities originate in \cite{bao}.
The hypergraph version in \cite{hyper} uses tests on tuples of points.
Grimaldi, Headrick, Hubeny and Shteyner \cite{real} proved completeness
of real contractions for graphs. Our extension treats arbitrary
symmetric submodular functions as local interactions. It can also be
viewed as a convex form of the expressibility duality for valued
constraints \cite{vcsp}. We use it to study the effect of bounded
arity and the limits of an inequality of Berta, Fanizza and Fraser
\cite{bff}. For quantum realization the relevant antecedents include
entanglement of assistance \cite{svw}, quantum access structures
\cite{gottesman}, and the stabilizer realization of hypergraph cuts
\cite{ww}. The full-size holographic applications use the facet theorems
of \cite{hc,cly,day}. We specify exactly where each enters.

\section{Operations on entropy tables}\label{operations}

The vector space of normalized symmetric tables on $m$ labels has
dimension $2^{m-1}-1$. Grouping and addition preserve all three cones
$\G,\Q,\B$. Elimination preserves $\B$ by applying submodularity to
two minimizing extensions and using their union and intersection as
competitors. Complementation gives symmetry. The same proof works
with any number of hidden sites. For graphs, elimination merely
forgets a terminal designation.

The graph cone is full dimensional. Indeed, for each nonempty
even-cardinality subset $U$, a unit star on $U$ gives
$S\mapsto\min(|U\cap S|,|U\setminus S|)$. Its expansion in sign
characters of the bits involves only subsets of $U$. The coefficient
on $U$ is nonzero, since for $|U|=2a$ the alternating sum is
$2(-1)^a\binom{2a-2}{a-1}$ by Pascal's identity. This triangular
family has the required cardinality. The cone is also polyhedral.
Choose one optimal cut per terminal question and identify hidden
vertices with identical lists of answers. This bounds the number
of vertices in terms of $m$ alone. Prescribing which cuts attain
the minima now gives finitely many linear systems in edge weights
and output entries. Their projections are polyhedral cones, and
the union is a cone closed under addition. This proves the assertion.

\begin{lemma}[Quantum elimination]\label{quantum}
For $h\in\Q(Vz)$, one has $\Hide_z h\in\Q(V)$.
\end{lemma}
\begin{proof}
First take a pure state $\psi$ and $l$ independent copies. Measure
the joint register at $z$ with the rank-one Haar measurement. If
its dimension is $D$, the unnormalized output vector is
$\sqrt D\langle v|\psi^{\otimes l}\rangle$, where $v$ is a uniform
unit vector and its register is understood. Write $q(v)$ for the
squared norm. The mean entropy vector of the normalized outputs
under $q(v)\dd v$ belongs to the closed cone. We show that its
entry for $S\subseteq V$, divided by $l$, tends to
$\min(h(S),h(R))$ with $R=V\setminus S$. This is \eqref{hide} by
purity. The upper bound follows from concavity on the two sides.

For the lower bound fix this one cut. Project onto the usual
spectral typical subspaces of $S^l$ and $R^l$, with tolerance
$l^{-1/4}$, and normalize to a vector $\phi$. The two projections
act on disjoint registers. The weak law, or Chebyshev's inequality
on the log eigenvalues, gives squared norm $1-o(1)$ before
normalization. In particular the trace distance to the initial
state tends to zero. The marginal of $\phi$ on each of $S^l,R^l$
has operator norm at most $\exp(-l h(S)+o(l))$ or
$\exp(-l h(R)+o(l))$, respectively, using natural logs. Indeed
projection on the other register can only decrease the
unnormalized marginal in the positive order.

For this vector put $M_v$ equal to the unnormalized output
marginal on $S^l$, $p_v=\tr M_v$. The Haar second moment gives
\[
 \int\tr M_v^2\dd v=
 \frac{D}{D+1}\left(\tr\phi_{S^l}^2+\tr\phi_{R^l}^2\right).
\]
Here $\phi_X$ denotes a reduced density matrix. To see the formula,
insert the swap on the two copies of $S^l$. The identity and the
swap on the measured register in the Haar moment give the purities
on $S^l$ and $S^lz^l$, respectively. By the entropy bound by
collision entropy and Jensen's inequality,
\begin{align*}
 \int p_v H(M_v/p_v)\dd v
 &\ge -\int p_v\log\frac{\tr M_v^2}{p_v}\dd v
            +\int p_v\log p_v\dd v\\
 &\ge -\log\int\tr M_v^2\dd v
 \ \ge\ l\min(h(S),h(R))-o(l).
\end{align*}
Zero-weight outcomes are omitted.

Applying the same measurement to two inputs at trace distance
$o(1)$ gives unnormalized output marginals whose integrated trace
norm difference is $o(1)$. Their outcome densities therefore have
$L^1$ distance $o(1)$. By adding and subtracting one normalized
output times the other density, the integrated trace distance of
normalized marginals under either law is also $o(1)$. The entropy
continuity bound $|H(\rho)-H(\sigma)|\le
\|\rho-\sigma\|_1\log(\dim S^l)+\log 2$ now costs $o(l)$.
This passes the lower bound to the original ensemble. Only the
comparison state $\phi$ used the cut. The measured ensemble was
fixed before $S$ was chosen.

Finally every element of $\Q$ is a limit of rescaled pure-state
tables by tensor products and rational approximation of coefficients.
The map \eqref{hide} is homogeneous and continuous.
\end{proof}

One maximally entangled pair realizes the two-site cut. Thus addition,
grouping and the lemma give the graph inclusion. Replacing pairs
by shared bits gives the hypergraph inclusion as well. A shared
bit on $U$ means the pure state uniform on the two constant strings
on $U$, with entropy table, in bits,
\[
 \cut_U(S)=\ind_{\{0<|U\cap S|<|U|\}}.
\]

\section{The complete profile of one site}\label{profile}

For a pure table on $Vz$ the conditional profile satisfies
\begin{equation}\label{profileeq}
 d(S)\ge d(T)\quad(S\subseteq T),\qquad
 d(S)=-d(V\setminus S).
\end{equation}
These follow from submodularity and symmetry. Conversely we have
the following exact projection theorem.

\begin{theorem}\label{profileT}
The images of $\B(Vz)$ and $\Q(Vz)$ under $h\mapsto d_h$ both
equal the polyhedral cone \eqref{profileeq}. Every real profile in this cone is realized exactly, in bits,
by a single finite-dimensional pure state. No closure or
rescaling is needed for this projection.
\end{theorem}
\begin{proof}
Given $d$, for $s>0$ take the function equal to $1$ where $d\ge s$,
to $-1$ where $d\le-s$ and to zero elsewhere. These functions
satisfy \eqref{profileeq}. Integrating them in $s$ gives $d$ and
uses only finitely many distinct functions. The zero profile is
trivial. For a nonzero three-valued profile let
$\mathcal A=\{S:d(S)\le0\}$. This is an upper set which contains
at least one of $S,V\setminus S$ for every $S$.

Take a fair bit $b$ at $z$. For each minimal member $M$ of
$\mathcal A$, distribute bits indexed by $M$ uniformly subject
to their sum modulo two being $b$. Conditioned on $b$ use
independent choices for distinct $M$. Give every label the tuple
of its bits. Replace the resulting uniform distribution on strings,
including $b$, by the normalized coherent sum of their basis vectors.

A set in $\mathcal A$ determines $b$ from its coordinate string.
If the complement of $S$ belongs to $\mathcal A$, tracing out that
complement makes the joint state on $zS$ block diagonal in $b$.
When $S$ also belongs to $\mathcal A$, the two conditional states
on $S$ have orthogonal supports. Thus $H(zS)=H(S)$.
When $S$ is outside $\mathcal A$, each $M$ contains a label
outside $S$. Flip one such bit for each $M$. The resulting
permutation acts solely on the complement and exchanges the two
conditional vectors of the remaining labels. Hence their reduced
states on $S$ agree, including all off-diagonal entries. This gives
$H(zS)=1+H(S)$. The remaining case follows by complement symmetry.

To realize a real multiple of this profile, retain the two normalized
conditional vectors just constructed. Replace their equal amplitudes
by $\sqrt{1-p}$ and $\sqrt p$, keeping the orthogonal bit at $z$.
In the two cases above the reduction to $zS$ is still block diagonal.
In the first case the same binary entropy appears on $S$ and $zS$.
In the second case the two reductions to $S$ coincide, so only
$zS$ gains that entropy. Complementarity gives the negative case.
Thus the entire profile is multiplied by
$H_2(p)=-p\log_2 p-(1-p)\log_2(1-p)$, ranging continuously
from zero to one on $[0,1/2]$. For each positive layer weight
$w$, tensor $\lfloor w\rfloor$ fair copies with one biased copy
for its fractional part, omitting the latter when integral.
There are finitely many layers and conditional entropies add.
In particular the number of qubits at $z$ is at most the sum
of the ceilings of the nonzero layer widths. This statement
concerns the profile only, not finite realization of a prescribed
full entropy table.
\end{proof}

The theorem gives a simple limitation on entropy inequalities.
Any linear form vanishing on all tables with $z$ trivial factors
through $d$, since $d=0$ is precisely this linear subspace.
If such a form holds on $\Q$, it already holds on $\B$. The same
projection also gives a way to turn a basic counterexample into a
quantum one when the target is a facet.

\section{Transfer and the geometry of a facet}\label{transfer}

Fix a test cone $K$ as in Theorem~\ref{mainT}. Write $K[U]$ for
the tables on $U$ whose images under \emph{all} maps $U\to V$
belong to $K$. This convention includes the purifier. Given a set
$U$ of bulk sites, a bulk table $h$ on $U$, and an undirected graph
on $U\sqcup V$, the output is
\begin{equation}\label{qes}
 g(S)=\min_{W\subseteq U}
 \left(h(W)+\sum_{ab}w_{ab}
       |\ind_{S\cup W}(a)-\ind_{S\cup W}(b)|\right).
\end{equation}
Additional unlabelled vertices may be included in $U$ with
trivial input registers. A prescribed terminal input is obtained
by taking a bulk copy of the label and a link of weight larger
than the range of all other costs. In the applications $K$ is
invariant under relabelling. For a general $K$ the grouping
condition always includes every ordering.

\begin{proposition}[One-site test]\label{onestep}
For $\mathcal C=\Q$ or $\B$, the following are equivalent.
\begin{enumerate}
\item Every $h\in\mathcal C(U)\cap K[U]$ has output in $K$ in
\eqref{qes}, for every finite $U$ and every choice of weights.
\item Every $h\in\mathcal C(Vz)\cap K[Vz]$ has $\Hide_z h\in K$.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition gives the second by pinning copies of $V$.
In reverse, add the area edges to the input. All their groupings
belong to $\G(V)$ and hence to $K$. To eliminate any site and
test any grouping of the survivors, first group the survivors,
keeping that site separate. Evaluation of \eqref{hide} on inverse
images gives the same answer in either order. The second condition
therefore preserves all the grouping constraints. Closure under
elimination lets us iterate to obtain \eqref{qes}.
\end{proof}

\begin{theorem}[Replacement at a facet]\label{replace}
Suppose there is a $y\in K[V]\cap\intr\Q(V)$ with $\ell(y)=0$.
This holds in particular when $\ell$ supports a facet of $\G(V)$
and $\ell<0$ somewhere on $\Q(V)$.
Given $h\in\B(Vz)\cap K[Vz]$ with
$\ell(\Hide_z h)<0$, there is a finite dimensional pure state on
$Vz$ passing the same grouping system and failing the same
eliminated inequality.
\end{theorem}
\begin{proof}
In the graph case take any relative interior point of the facet.
All its groupings are graph tables. If this point were on the
quantum boundary, a supporting functional of $\Q(V)$ there would
also support the full-dimensional graph cone there. It would be a
positive multiple of $\ell$, contrary to the quantum violation.

By Theorem~\ref{profileT} there is $k\in\Q(Vz)$ with
$d_k=d_h$. Hence $h-k=u^0$ for a signed symmetric table $u$
on $V$, with superscript $0$ denoting a trivial extra label.
For large $b$ the table $u+by$ belongs to $\Q(V)$, so
\[
 h+b y^0=k+(u+by)^0\in\Q(Vz).
\]
Adding $by^0$ commutes with elimination and gives zero change in
the target slack.

All grouped inequalities are preserved since $y\in K[V]$.
To obtain a single finite state, add an arbitrarily small positive
multiple of an interior point of $\G(Vz)$. Every nonzero pulled
back test is now strict, since it is nonnegative on this
full-dimensional cone. By continuity the strict violation persists
for a sufficiently small addition. Approximate the result by a
rescaled tensor product of finite states. There are finitely many
constraints, and any which vanish identically need no approximation
margin. Homogeneity removes the rescaling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainT}]
Apply Theorem~\ref{replace} in one direction and strong subadditivity
in the other. Proposition~\ref{onestep} applies to the whole
system. If a basic table violates a facet after elimination, that
facet cannot hold throughout $\B(V)$, since $\B$ is closed under
elimination. For the finite tests choose, for each cut, which of
the two entries realizes the minimum, impose those comparisons,
and impose a target violation of at least one by rescaling. This
is a finite list of linear feasibility problems.
\end{proof}

There is a smaller test in an important special case. Say that a
functional on symmetric tables \emph{separates the labels} if for
every pair of labels some cut with nonzero coefficient separates
the pair. Here complementary coefficients have already been combined.
For a profile $d$ define
\begin{equation}\label{gap}
 D_t(S)=\ind_{\{t\in S\}}d(S)-\min(0,d(S)).
\end{equation}
These are symmetric tables with $D_t=\Pin_t h-\Hide_z h$.

\begin{theorem}[Profile criterion]\label{profilecrit}
Let $\ell$ be a graph facet separating the labels, nonnegative
on $K$ and negative somewhere on $\Q(V)$. Write the tests defining
$K[Vz]$ as $L\ge0$. Keep only those for which $L(u^0)=0$ for all
symmetric normalized $u$ on $V$. Such an $L$ is a linear form
$L^\partial$ in the profile. A quantum input passing all tests
and giving $\ell(\Hide_z h)<0$ exists if and only if there is
a profile \eqref{profileeq} with
\begin{equation}\label{profiletest}
 L^\partial(d)\ge0\quad\text{for all retained tests},\qquad
 \ell(D_t)>0\quad(t\in V).
\end{equation}
\end{theorem}
\begin{proof}
Necessity follows by pinning. For sufficiency, realize the profile
by $k\in\Q(Vz)$. We can choose a signed $u$ on $V$ such that
\[
 -\min_t\ell(\Pin_t k)<\ell(u)<-\ell(\Hide_z k).
\]
Let $y$ be a relative interior point of the graph facet. Consider
$k+(u+by)^0$ as $b$ increases. This is quantum for large $b$,
as above. For each grouping test $L$ the restriction
$u\mapsto L(u^0)$ is nonnegative on $\G(V)$. If positive at $y$,
it gives a strict inequality for large $b$. If zero there, this
restriction is identically zero or a positive multiple of $\ell$.
In the former case the first set of conditions in
\eqref{profiletest} applies. In the latter case the grouping cannot
identify two labels of $V$, since then no cut of the restriction
could separate them. Hence, up to relabelling, the grouping
just attaches $z$ to one $t$. Its value is positive by the choice
of $u$. The eliminated target remains strictly negative. The last
approximation step of Theorem~\ref{replace} finishes the proof.
\end{proof}

\begin{corollary}[A graph witness]\label{graphwitness}
Under the facet hypotheses of Theorem~\ref{profilecrit}, take
$K=\G(V)$. If any graph table $a$ on $Vz$ satisfies
\[
 \ell(\Hide_z a)<\min_{t\in V}\ell(\Pin_t a),
\]
the full grouping system fails to transfer, with a finite pure
quantum counterexample. If in addition $\ell(\cut_V)<0$, it suffices
to add to $a$ a multiple of $\cut_V$ and a large multiple of a
relative interior graph-facet table, both with $z$ trivial, followed
by approximation.
\end{corollary}
\begin{proof}
Every retained test holds on a graph. In the proof just given the
interval for $\ell(u)$ lies on the negative axis, so in the last
case we may take $u$ to be a positive multiple of $\cut_V$.
\end{proof}

\section{Pinning and matching}\label{matching}

There is a useful sufficient test which uses no entropy-cone
enumeration. Write an inequality as a list of positive cuts paying
for a list of negative cuts, with repetitions for integral coefficients.
For each positive cut choose a minimizing extension to $Vz$ and call
the terminal side containing $z$ its chosen side.

\begin{lemma}[Matching]\label{match}
It suffices to consider choices of sides that meet pairwise.
Suppose that for every such choice one can find a terminal $t$
with the following property. Orient all cuts to contain $t$.
For each positive cut $P$ whose chosen side avoids $t$, assign
a distinct negative cut $R$ with $R\subseteq P$ in this orientation.
Then the inequality survives one elimination for every basic input
on which all pinnings satisfy the inequality.
\end{lemma}
\begin{proof}
To remove ties add a small link from $z$ to a fixed terminal.
For a finite set of cuts an arbitrarily small generic weight gives
unique minima. If pinning hypotheses are needed also for the
perturbed table, one can instead evaluate the certificate below
on the original table using the selected minimizers. For disjoint
terminal sides the minimizing extensions are disjoint by
\eqref{posi} and uniqueness. Thus two chosen sides cannot be
disjoint.

Start with the inequality pinned at $t$. For each mismatch replace
$Pz$ by $P$ and its matched $Rz$ by $R$. The change in slack is
\[
 h(P)-h(Pz)+h(Rz)-h(R)=\I(z:P\setminus R\mid R)\ge0.
\]
All positive terms now attain their minima. Taking minima for the
negative terms only increases the slack.
\end{proof}

\begin{proposition}[Ingleton]\label{ingleton}
Suppose all groupings of a basic table satisfy
\begin{equation}\label{ing}
 h(AB)+h(AC)+h(AD)+h(BC)+h(BD)
 \ \ge\ h(A)+h(B)+h(CD)+h(ABC)+h(ABD).
\end{equation}
This condition survives arbitrary eliminations and addition of
ordinary hypergraph cut terms. In particular it transfers through
the hypergraph version of \eqref{qes}.
\end{proposition}
\begin{proof}
For one elimination write $E$ for the purifier and list the
positive pairs whose two-label side is chosen. They form an
intersecting family of edges, hence a star or a triangle. A full
list of edges incident to one label is already a pinning, with
the empty list given by $E$. Up to $A\leftrightarrow B$ and
$C\leftrightarrow D$, the other possibilities have the following
certificates. The table uses the original orientation of
\eqref{ing} for readability.
\[
\begin{array}{c|c|c|c}
 \text{chosen pairs}&\text{pin}&\text{positive change}
   &\text{negative change}\\ \hline
 AB&E&AB\to ABz&ABD\to ABDz\\
 AC&E&AC\to ACz&ABC\to ABCz\\
 AB,AC&A&ADz\to AD&Az\to A\\
 AC,AD&A&ABz\to AB&Az\to A\\
 AB,AC,BC&C&AB\to ABz&ABD\to ABDz
\end{array}
\]
Each row adds one conditional mutual information. A single
hyperedge satisfies \eqref{ing} under every grouping by substituting
$\cut_U$ for the $2^5$ possible supports $U$. Equivalently, if
$\I(A:B)>0$ on this table then $A,B\in U$. When $C,D\in U$,
$\I(C:D)$ covers this cost, and when either is missing the
corresponding conditional mutual information covers it.
Addition and the argument of Proposition~\ref{onestep} finish.
\end{proof}

This gives a direct answer to the Ingleton transfer question in
\cite[Sec.~5]{ahr}. The input need only obey Ingleton under
grouping, a weaker hypothesis than having a hypergraph representation.

\section{Five parties}\label{five}

Use the eight representatives and numbering in \cite[Table~1]{hc}.
We include the exact finite checks as \texttt{qes.py}, a standalone
Python program using only the standard library. The following
instructions also specify the checks independently.

\paragraph{Positive cases.}
Orbit 1 is subadditivity. Orbits 2 and 3 are instances of
monogamy of mutual information,
\[
 h(AB)+h(AC)+h(BC)\ge h(A)+h(B)+h(C)+h(ABC),
\]
possibly on grouped registers. The pinning proof for the ungrouped
form chooses the purifier for no pairs, a common vertex for two
pairs, and for a singleton pair adds $z$ to that pair and to
$ABC$ from a purifier pin. For all three pairs take a pin at $A$,
add $z$ to $BC$ and replace $Az$ by $A$ on the right.
The same identities apply to groups.
This recovers the MMI transfer result of \cite{ahr}.

Here and below a row of words denotes a sum of the corresponding
entropies. The other positive tests have the following lists.
\begin{align*}
 4:\quad & ABC,\ ABD,\ ACE,\ BDE,\ CDE\\
 &\hspace{9mm}\ge AB,\ AC,\ BD,\ CE,\ DE,\ ABCDE,\\
 8:\quad & AD,\ BC,\ ABE,\ ACE,\ ADE,\ BDE,\ CDE\\
 &\hspace{9mm}\ge A,\ B,\ C,\ D,\ AE,\ DE,\ BCE,\ ABDE,\ ACDE.
\end{align*}
For each positive list $(P_i)$ enumerate its $2^s$ choices of
$P_i$ or complement in $V=ABCDEF$, dropping a choice if any
two chosen sets are disjoint. For each $t\in V$ let $U$ be the
list of complements of chosen sets missing $t$, and let $W$
be the negative list oriented to contain $t$. Compute
\[
 M(\varnothing,W)=1,\qquad
 M((P,U'),W)=\max_{j:\,W_j\subseteq P}
      M(U',W\setminus\{W_j\}),
\]
with empty maximum zero and deletion by index. The numbers are
\[
\begin{array}{c|rrr}
 &\text{choices}&\text{retained}&\max_t M=1\\ \hline
 4&32&32&32\\
 8&128&64&64
\end{array}
\]
The two short loops are in \texttt{pinning} and \texttt{match}.
Lemma~\ref{match} proves transfer under all groupings for these
two orbits.

\paragraph{Three finite pure states.}
Use entropy in base seven. For a word of length $s\le6$ in the
labels $A,B,C,D,E,F,Z$, put one seven-level coordinate at each
letter, retaining repetitions. Use the pure uniform superposition
of the evaluation vectors of polynomials of degree less than $k$
over $\F_7$ at $s$ distinct points. For a cut selecting $j$
positions its entropy is
\begin{equation}\label{code}
 f_{s,k}(j)=\min(j,k)+\min(s-j,k)-k .
\end{equation}
Indeed a uniform linear subspace state of dimension $k$ has
Schmidt rank equal to the size of the quotient by the two
subspaces supported separately on the two sides. The quotient
classes give equal Schmidt coefficients and disjoint cosets on
each side. The two projection ranks in this case follow from
Vandermonde interpolation.

Every example contains the common block $ABCDEF$ with $k=2$.
Tensor it with the blocks on one row below, each with $k=s/2$.
Repeated words specify independent tensor factors.
\begin{center}\small
\begin{tabular}{c@{\qquad}l}
\toprule
Target & Additional blocks\\ \midrule
5 & \texttt{AABCDE ABCDEE BCDEFF AABCDZ BBCDEZ ABFZ ABFZ}\\
6 & \texttt{AABCDE ABCCEF ABCEEF BDEF ABDDEF DZ ABBCFZ BDFZ ACEFFZ}\\
7 & \texttt{ABDDEF ACDEFF BCDEEF ABCZ AACDEZ BCCDFZ ABBEFZ}\\
\bottomrule
\end{tabular}
\end{center}
Here $Z$ is the only site to be eliminated. For example, the
common block alone contributes $0,1,2,2,2,1,0$ on cuts containing
$0$ through $6$ physical letters of that word.

\begin{proposition}\label{explicit}
For each row every grouping into six labels is in $\G(ABCDEF)$.
The eliminated table violates the specified representative.
The two sides of the three tests evaluate respectively to
$134<136$, $286<288$ and $124<126$.
\end{proposition}
\begin{proof}
It suffices to join each possible pair of the seven labels.
Any further merging and introduction of empty registers preserves
graph tables. For each of the 21 choices, put the merged label
first and the others in alphabetical order. Apply every permutation
of six labels to each of the eight tests, retaining distinct
coefficient lists after identifying complementary subsets.
For a list $(c_X)$ evaluate the integer
\[
 \sum_X c_X\sum_{\text{blocks }w} f_{|w|,k_w}
       \big(\#\{j:w_j\text{ lies in the groups indexed by }X\}\big).
\]
Here are the orbit sizes, minima over all groupings and orbit
elements, and numbers of zeros among the $21$ times that many
tests. Entries in each triple refer to the examples in table order.
\[
\begin{array}{c|r|c|r@{\,,\,}r@{\,,\,}r}
 &\text{size}&\text{minima}&\multicolumn{3}{c}{\text{zeros}}\\\hline
 1&15&(0,0,0)&231&215&228\\
 2&20&(0,0,0)&64&65&51\\
 3&45&(0,0,0)&75&75&45\\
 4&72&(0,0,0)&38&32&30\\
 5&10&(0,0,0)&7&7&3\\
 6&60&(0,0,2)&14&4&0\\
 7&60&(0,0,0)&53&39&24\\
 8&90&(0,0,0)&3&6&3
\end{array}
\]
The classification in \cite{hc} gives the first assertion. For
the second, evaluate the same sum of block entropies for $X$ and
$XZ$ separately and take the smaller total before multiplying
by $c_X$. The three rows of minimum slacks by orbit are
\[
\begin{pmatrix}
 0&1&2&1&-2&2&0&2\\
 0&1&0&1&0&-2&-2&2\\
 0&3&2&1&2&4&-2&4
\end{pmatrix}.
\]
For clarity, the first violated test evaluates as follows.
\[
\begin{array}{c|rrrrrrrrrr}
  + & ABC&ABD&ABE&ACD&ACE&ADE&BCE&BDE&CDE\\
    & 14&14&14&15&15&15&16&16&15\\ \hline
  - & AB&AC&AD&BE&CE&DE&BCD&ABCE&ABDE&ACDE\\
    & 15&14&14&15&12&12&18&11&11&14
\end{array}
\]
The program includes all coefficient lists, plus a fourth state
giving $216<220$ for the first of these tests.
\end{proof}

For at most four parties the graph cone is given by subadditivity
and grouped MMI \cite{bao}. Their preservation and the preceding
examples establish the low-party part of Theorem~\ref{mainH}.

\section{Failures at every larger size}\label{large}

We use Dayawansa's graph facet theorem \cite[Sec.~3]{day}.
We give the functional in tripartite form to make the fixed size
of the calculation transparent. For disjoint arguments write
\[
 T(X:Y:Z\mid W)=\I(X:Y\mid ZW)-\I(X:Y\mid W)
\]
and omit $W$ when empty. Use $n=6+k$ physical labels $1,\ldots,6$
and $a_1,b_1,a_2,b_2,\ldots$ in alternating order for $k$ terms.
Write $u=\ceil{k/2}$, $v=\floor{k/2}$, and
\[
 A=\{2,a_1,\ldots,a_u\},\quad B=\{3,b_1,\ldots,b_v\},\quad
 C_j=\{4,a_{j+1},\ldots,a_u\},\quad P_j=\{3,b_1,\ldots,b_j\}.
\]
The purifier is $o$. By \cite[eqs.~(7)--(9)]{day} the following
functional supports a facet of the graph cone,
\begin{align}
 L_k={}&2T(1:B:5\mid4)+T(1:B:4\mid6)
             +T(15:6A:4)+T(16:5A:4)\notag\\
      &+T(A:5:6)+T(3:C_0:6\mid5)
             +\sum_{j=1}^v T(C_j:6:b_j\mid5P_{j-1}).\label{Lk}
\end{align}
Here digits in a word denote individual labels. The three
unconditioned terms give $L_k(\cut_V)=-3$. The functional
separates the labels. Indeed $14B$, $16B$, $145$, $146$, $46A$,
$46B$, $56B$, $156A$ and $45A$ have positive coefficients and distinguish
the classes $o,1,A,B,4,5,6$. Within $A$ use the cuts
$5C_jP_j$ for $0\le j<u$, and within $B$ use $5C_{j+1}P_j6$
for $0\le j<v$. These cuts have positive coefficients by expanding
\eqref{Lk}. They separate the initial label of each class and all
the successive members.

Take a star with an internal center, of weights
\begin{equation}\label{smallstar}
\begin{array}{c|rrrrrrr|cc|r}
     &o&1&2&3&4&5&6&a_j&b_j&z\\ \hline
 w   &0&3&1&1&3&3&1&0&0&1 .
\end{array}
\end{equation}
The total is $13$. Write $a$ for its entropy table. Then
\begin{equation}\label{pinvalues}
\begin{array}{c|r|rrrrrrr|cc}
 &\Hide_z&\Pin_o&\Pin_1&\Pin_2&\Pin_3&\Pin_4&\Pin_5&\Pin_6&
       \Pin_{a_j}&\Pin_{b_j}\\ \hline
 L_k &0&8&3&6&6&1&2&6&5&6 .
\end{array}
\end{equation}
Here is a direct verification. For $k=0$ substitute
$\min(w(S),12-w(S))$ for elimination and
$\min(w(S)+e,13-w(S)-e)$ for a pin, where
$e=\ind_{\{t\in S\}}$. Each term expands as
\begin{align*}
 T(X:Y:Z\mid W)&=h(XYW)+h(XZW)+h(YZW)+h(W)\\
             &\quad-h(XW)-h(YW)-h(ZW)-h(XYZW).
\end{align*}
Terms with an empty main argument vanish, so ordinary pins for
larger $k$ give the same numbers. An $a_j$ pin acts as a pin
at 2 in the first five summands and replaces 4 by $4z$ in
the sixth. Each $b_j$ pin acts as a pin at 3 by the chain rule
\[
 T(3:4:6\mid5)+T(4:6:z\mid53)=T(3z:4:6\mid5).
\]
This proves \eqref{pinvalues} for all $k$. Corollary~\ref{graphwitness}
now applies, with $\tfrac16\cut_V$ giving a slack of $-1/2$
after elimination and at least $1/2$ at every pin, before the
arbitrarily small approximation. Together with Section~\ref{five}
this proves the threshold for the full system.

\subsection{The cyclic family}
Let $n=2k+1$, $k\ge1$. On $\mathbb Z/n$ let $Q_i$ be the
length-$k$ interval starting at $ik$ and let $P_i$ be its
complement among the physical labels. Write $o$ for the purifier.
The cyclic inequality is
\begin{equation}\label{cyclic}
 L(h)=\sum_{i\in\mathbb Z/n}\big(h(P_i)-h(Q_i)\big)-h(o)\ \ge0 .
\end{equation}
It is the $(n,1)$ toric facet of Czech, Liu and Yu \cite{cly}.
It separates the labels and gives $-1$ on $\cut_V$. For $n=3,5,7$
the matching test works on every choice of sides. This is a
check of $8,32,128$ choices, respectively, using the recurrence
of Section~\ref{five}. The supplied program includes these cases.

For $n\ge9$ mark the indices $U=\{0,3,6\}$ and write $F$ for
the other indices. As $i$ varies, the single physical label
outside $Q_i\cup Q_{i+1}$ runs once through the labels. Give
that label weight 1 if either $i$ or $i+1$ is marked and 3
otherwise. Give $o$ and the extra site $z$ weight 1 each.
The total physical weight is $W=3n-12$.
Since consecutive intervals are disjoint, their combined
weight is $W$ minus the weight just assigned. The adjacent
sums determine the individual weights on an odd cycle. They give
\[
 w(Q_i)=\begin{cases}
 (W+1)/2 & i\in U,\\
 (W-3)/2 & i\in F .
 \end{cases}
\]
For the resulting star $a$ the profile satisfies
\[
 \begin{array}{c|rr}
   &i\in U&i\in F\\ \hline
 d(P_i)&1&-1\\
 d(Q_i)&0&1
 \end{array}
 \qquad d(o)=1 .
\]
Thus $L(\Hide_z a)=n-7$. A pin at $o$ increases this by
$n-4$. At a physical terminal $t$, each unmarked pair of terms
in \eqref{cyclic} contributes zero to the change, leaving
\[
 L(\Pin_t a)-L(\Hide_z a)=|\{i\in U:t\notin Q_i\}|.
\]
The indices whose intervals contain $t$ form an independent set
of size $k$ on the cycle. Such a set has exactly one edge with
both endpoints outside it. If it contained all three marked
positions, every one of the three odd gaps $3,3,n-6$ would
require such an edge. Therefore the change is strictly positive.
Apply Corollary~\ref{graphwitness}. This completes the proof of
Theorem~\ref{mainH}.

\section{A spatial version of the obstruction}\label{space}

We make precise how the finite examples bear on a geometric
minimization. At leading order one can require the bulk inequalities
on \emph{all} spatial partitions, allowing cuts through the supports
of the seven registers. There is a uniform finite-copy estimate
behind this statement.

\begin{proposition}\label{spatial}
There is a connected smooth compact surface with six boundary
circles and a sequence of pure bulk states such that the normalized
bulk entropies converge uniformly over regions. Every grouping
into six measurable regions of the limiting bulk functional is a
graph entropy table. The boundary functional obtained by minimizing
relative perimeter plus the limiting bulk entropy violates the
fifth five-party representative. The same construction works for
each of the counterexamples to full transfer above with the
corresponding number of boundary circles.
\end{proposition}
\begin{proof}
Take any finite pure example $h$ on $Vz$ with all groupings into
$V$ graph tables and $g=\Hide_z h$ violating $\ell\ge0$. Use a
surface with one straight cylindrical collar per terminal, of
length one and circumference $c_i>h(i)$. Beyond each collar
taper to a neck of circumference $\eps$ and join the necks to
a common central surface. Smooth the joins outside the straight
collars and keep a cross section of length $\eps$ in each neck.
Use one patch per collar, equal to the straight cylinder, and
one patch in the central body for $z$.

In each patch place a distinguishable particle in a uniform
normalized spatial mode. Its internal register is the corresponding
factor of $l$ copies of the input. Spatial modes are independent.
The local Hilbert space includes a vacuum, so a one-particle mode
splits over a region and its complement in the usual orthogonal
one-particle and vacuum sectors. For a measurable region $R$ let
$p_i$ be its fraction of patch $i$. Draw one independent uniform
position in each patch and let $X_R$ be the random set of labels
inside $R$. In the entropy units used for $h$ we have exactly
\begin{equation}\label{probsector}
 H_l(R)=l\,\E h(X_R)+\sum_{i\in Vz} h_2(p_i),
\end{equation}
where $h_2$ is binary entropy in the same base. Indeed the
occupancy pattern is an orthogonal flag on each side, and given
the pattern the internal registers contribute $l$ times their
original entropy. Hence $H_l/l$ converges uniformly to
$H_\infty(R)=\E h(X_R)$. For any partition, draw the positions
once for all unions of parts. Conditional on the positions the
table is a grouping of $h$. Its mean is therefore in $\G(V)$.

Minimize relative perimeter plus $H_\infty$ over regions with
prescribed trace $S$ on the outer circles. For piecewise smooth
regions the perimeter in collar $i$ is at least $c_i$ times
the probability that a point there disagrees with the prescribed
bit. Indeed project the separating curves onto the circular
coordinate. Every axial line on which a disagreement occurs
must meet a separating curve. The same bound for sets of finite
perimeter follows by one-dimensional slicing of the variation
in the axial direction. Changing the bit of site $i$ changes
$h$ by at most $h(i)$ by subadditivity and symmetry. Correcting
all terminal bits in the random set thus costs no more than the
perimeter, and the remaining $z$ choice costs at least $g(S)$.
For the upper bound select whole terminal lobes according to $S$
and put the central body on an optimal side for $z$. This costs
at most $|V|\eps$ in neck sections. Consequently the infimum
$G(S)$ satisfies
\[
 g(S)\le G(S)\le g(S)+|V|\eps.
\]
Uniform convergence in \eqref{probsector} allows the same infimum
to be taken before the limit, using area coefficient $l$ and
dividing by $l$. The upper competitors have zero positional
entropy. For the first row in Section~\ref{five}, $\eps=1/100$
gives $134+54\eps<136$. In general take $\eps$ small compared
with the strict gap divided by $|V|$ times the sum of the
positive coefficients.
\end{proof}

The finite network assertion concerns exact entropies. The
spatial assertion concerns the leading functional. In particular
the bounded positional term in \eqref{probsector} has not been
assumed to obey holographic inequalities. The construction uses
the static variational rule alone.

\section{A dual description of arbitrary networks}\label{networks}

The preceding results impose tests on a whole bulk input. We
now prescribe the interactions from which the input may be built.
Let $\Lib$ be any collection of basic tables, possibly of different
finite arities. A placement of a table $h_e$ on a set $U$ is a map
$v_e$ from its label set to $U$. Repetitions are permitted. A
network with terminals $V\subseteq U$ has cost and output
\begin{equation}\label{cost}
 c(W)=\sum_e\lambda_e h_e(v_e^{-1}W),\qquad
 g(S)=\min_{W\cap V=S} c(W),\qquad \lambda_e\ge0 .
\end{equation}
Write $\Net(\Lib)(V)$ for the closed cone of these outputs. Separate
networks can be added by identifying only terminals. Also $\Net$
is idempotent by substituting networks and minimizing in stages.
Continuity handles closure. In particular
$\Net(\B)=\B$, $\Net(\Q)=\Q$, and ordinary edges generate $\G$.
For a finite collection of polyhedral local cones the outputs at
each fixed size already form a polyhedral cone, by the compression
argument of Section~\ref{operations}. This applies to bounded
arities of $\B$.

On the real coordinates indexed by the labels of $h$ put
\begin{equation}\label{extension}
 h^\sharp(x)=\int_{\R} h(\{v:x_v>s\})\dd s.
\end{equation}
It is the Lov\'asz extension. For clarity, if $\pi$ is an ordering
and $A_j$ its first $j$ elements, assign
$s_{\pi(j)}=h(A_j)-h(A_{j-1})$. Diminishing returns gives
$s(Y)\le h(Y)$ on every subset, with equality on the chain.
Here $s(Y)=\sum_{v\in Y}s_v$. Since $s(V)=0$ on the local label
set, summation by parts gives $s\cdot x\le h^\sharp(x)$, with
equality for $x$ sorted in decreasing order. Thus $h^\sharp$ is
the maximum of finitely many linear forms. It is an even seminorm
by symmetry.

Consider a proposed inequality
\begin{equation}\label{general}
 \sum_{i=1}^p\alpha_i g(P_i)\ge
 \sum_{j=1}^q\beta_j g(R_j),\qquad \alpha_i,\beta_j>0.
\end{equation}
Use the cube $\Omega=\{0,1\}^p$ and terminal columns
$p_t=(\ind_{t\in P_i})_i$, $r_t=(\ind_{t\in R_j})_j$.
One can discard a pattern if two of its bits specify sides of
the corresponding positive cuts that are disjoint in $V$.
The reduced domain will also be denoted by $\Omega$. We omit
trivial cuts in \eqref{general}.

\begin{theorem}[Simultaneous contraction]\label{contraction}
Assume the collection contains at least one nonzero table.
Inequality \eqref{general} holds throughout $\Net(\Lib)(V)$ if
and only if there are functions $x_j:\Omega\to[0,\beta_j]$ with
$x_j(p_t)=\beta_j r_t(j)$ satisfying
\begin{equation}\label{contract}
 \sum_{j=1}^q h^\sharp\big((x_j(z_a))_a\big)
   \le \sum_{i=1}^p\alpha_i h(\{a:z_a(i)=1\})
\end{equation}
for every $h\in\Lib$ and every tuple of patterns $(z_a)$ indexed
by its labels. Either the full or the reduced domain can be used.
With consistent pins, failure has a witness with at most
$|\Omega|$ vertices and $1+q(|\Omega|-|\{p_t\}|)$ local terms,
apart from duplicating coincident terminal columns.
\end{theorem}
\begin{proof}
Any nonzero table gives a positive two-label edge by using a
nonzero cut to place all labels at just two vertices. If two
terminals coincide on the positive side and differ on the
negative, such an edge violates \eqref{general}. Otherwise we
may treat coincident pins as a single terminal. A witness built
on the smaller terminal set extends by assigning zero cost to
unused duplicate terminals.

For sufficiency in a given network choose minimizing cuts $W_i$
for the $P_i$. Membership gives each vertex a pattern. For the
reduced domain choose minima consistently, by adding arbitrarily
small generic edge weights between hidden vertices and terminals.
For any nontrivial terminal question distinct hidden assignments
differ on some such edge, so all these minima can be made unique.
Disjoint terminal sides then have disjoint minimizing extensions
by \eqref{posi}, including when one or both sides are complements.
Take a limit after applying the argument. For each $j$ the sites
whose $x_j$ values exceed a threshold in $(0,\beta_j)$ give a
competitor for $R_j$. Integrate its cost and sum over $j$.
Inequality \eqref{contract} on each local term gives the result.

For necessity take the compact box of all free values of the
$x_j$. Each placement gives a convex continuous function $F_e$,
the left side minus the right side of \eqref{contract}. If the
sublevel sets $F_e\le0$ have empty intersection in this box,
compactness and Helly's theorem give a finite subfamily of size
at most one plus the dimension of the box with the same property.
Thus $\min_x\max_e F_e(x)>0$. Convex minimax gives weights
$\lambda_e\ge0$ summing to one with
$\min_x\sum_e\lambda_e F_e(x)>0$. Use the selected placements
on the vertex set $\Omega$, with these weights.

For a negative coordinate the minimum of the sum of the
extensions in \eqref{contract} is exactly $\beta_j g(R_j)$.
The lower bound follows by integration over its levels and the
upper bound by taking $\beta_j$ times an optimal cut indicator.
The coordinates can be optimized separately. The positive costs
in \eqref{contract} are the costs of the coordinate cuts, hence at
least the corresponding positive minima. Strict positivity thus
gives a violating network.
\end{proof}

For graphs the local condition is weighted $\ell^1$ contraction
\cite{real}. For ordinary hyperedges it compares sums of coordinate
ranges, allowing real output coordinates. At rational polyhedral
local cones it is enough to test the generating rays. Sorting
each negative coordinate, or using all greedy linear forms, gives
a finite rational system. For quantum tables the theorem supplies
a characterization by simultaneous contractions, without an
assumption of polyhedrality.

\section{When a single interaction suffices}\label{single}

Suppose the right side of \eqref{general} consists of singleton
terms. There is a contraction independent of the particular local
table. Establishing this requires some care since a local marginal
can be negative.

\begin{theorem}[Singleton test]\label{singleton}
Suppose the local collection is closed under identifying labels
and eliminating labels. A linear inequality
\begin{equation}\label{singletonineq}
  \sum_i \alpha_i g(P_i)\ \ge\ \sum_{t\in V} b_t g(t),
  \qquad \alpha_i,b_t\ge0,
\end{equation}
holds throughout $\Net(\Lib)(V)$ if it holds for placements of
individual local tables directly on $V$. In particular this
applies to the basic or quantum classes with an arity bound and
to ordinary hyperedges of bounded size, including zero tables.
\end{theorem}
\begin{proof}
Discard zero positive coefficients and assume some interaction is
nonzero. On the pattern cube use weighted Hamming distance $d$
with weights $\alpha_i$. The two-point test gives
$d(p_t,p_u)\ge b_t+b_u$ for distinct terminals. Hence
\[
 x_t(q)=(b_t-d(q,p_t))_+
\]
has the prescribed pins, and the positive supports of the functions
are disjoint. We prove \eqref{contract}.

Fix a local table $h$ with label set $J$ and patterns $q_v$
for $v\in J$. Start with the disjoint clusters
$C_t=\{v:x_t(q_v)>0\}$. In each choose greedy increments $s_v$
for $h$ in increasing order of $d(q_v,p_t)$, starting from the
empty set separately for each cluster. Then
\[
 h^\sharp((x_t(q_v))_{v\in J})
     =\sum_{v\in C_t}s_v(b_t-d(q_v,p_t)).
\]
If some set of unassigned labels lowers $h(C_t)$ when added
to $C_t$, choose an inclusion-minimal such set and append it to
that cluster, again in increasing order of distance. Extend the
greedy increments in this order. The new increments have
nonnegative proper prefix sums and strictly negative total.
Their multipliers $b_t-d(q_v,p_t)$ are nonpositive and
nonincreasing. Summation by parts shows that the new contribution
is nonnegative. Repeat until no such addition is possible.
For the resulting disjoint clusters and the unassigned set $D$
we have
\begin{align}
 s(C_t)&=h(C_t),\quad s(Y)\le h(Y)\quad(Y\subseteq C_t),\notag\\
 \sum_t h^\sharp(x_t(q))&\le
   \sum_t\sum_{v\in C_t}s_v(b_t-d(q_v,p_t)),\label{cluster}\\
 h(C_t\cup Z)&\ge h(C_t)\quad(Z\subseteq D).\notag
\end{align}

Define $f(S)=\min_{Z\subseteq D} h(Z\cup\bigcup_{t\in S}C_t)$.
This is a permitted local test by the closure hypotheses,
placing the remaining labels at their terminals. In particular
$f(t)=h(C_t)$. For any $W\subseteq J$ and $S\subseteq V$ we claim
\begin{equation}\label{discrepancy}
 f(S)\le h(W)+
 \sum_t\sum_{v\in C_t}s_v|\ind_{v\in W}-\ind_{t\in S}|.
\end{equation}
Start with $W'=(W\cap D)\cup\bigcup_{t\in S}C_t$.
Removing $X\subseteq C_t$ from a set containing $C_t$ decreases
its cost by at most
$h(C_t)-h(C_t\setminus X)\le s(X)$, by submodularity.
Adding a subset of a disjoint cluster has the same bound on the
decrease, by passing to complements. One such change per cluster
takes $W'$ to $W$, proving \eqref{discrepancy}, even for negative
increments.

Apply \eqref{discrepancy} to $S=P_i$, $W=\{v:q_v(i)=1\}$.
After weighting by $\alpha_i$ and summing, the error is
$\sum_{t,v\in C_t}s_v d(q_v,p_t)$. The assumed inequality for
$f$ and \eqref{cluster} give \eqref{contract}.
\end{proof}

\begin{corollary}[Domination with prescribed singleton values]
For the basic class of arity at most $r$, each network table
dominates a sum of directly placed local tables with exactly
the same singleton values. For hyperedges of arity at most $r$
the sum can be taken to consist of such hyperedges.
\end{corollary}
\begin{proof}
Add to the polyhedral cone of direct sums the nonnegative
orthant on nonsingleton coordinates, choosing one coordinate per
complementary pair and retaining singleton coordinates whenever
possible. A separating functional must be nonnegative on these
orthant directions. Moving its negative singleton coefficients
to the right gives \eqref{singletonineq}, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainA}]
Inequality \eqref{monog} has the required form after rearrangement.
In a single placement with $s\le r$ occupied sites, take $i$
occupied. When $s\le2$, subadditivity and symmetry bound the sum
by $2g(i)$. Otherwise for distinct $j,k$ different from $i$,
\[
 \I_g(i:j)+\I_g(i:k)\le2g(i)
\]
by \eqref{posi}. Average over such pairs among the occupied
sites. This gives the bound $(s-1)g(i)$.

For \eqref{average}, suppose first that the table is directly
placed at $s$ distinct sites after identifying repetitions,
$2\le s\le r$. The means $u_j$ of its entropies on $j$ of
these sites form a symmetric concave sequence, by averaging
the diminishing marginal inequality along a random permutation.
Thus $u_j\ge u_1$ for $0<j<s$, and
\[
 \overline g_k\ \ge\ p_s u_1,\qquad
 p_s=1-\frac{\binom{k}{s}+\binom{m-k}{s}}{\binom ms},
 \qquad \overline g_1=\frac{s}{m}u_1 .
\]
The probability $p_s$ that a sample without replacement meets
both colors has nonincreasing increments from $s=1$ onward.
Indeed the event that the first color change occurs at draw
$s+2$ implies the corresponding change at $s+1$ after deleting
the first draw. Also $p_3/3=p_2/2$ by counting differently colored
pairs in a triple. Hence $p_s/s$ is nonincreasing for $s\ge2$.
Theorem~\ref{singleton} proves both bounds for all networks.

Take the sum of unit shared-bit tables on all $r$-subsets.
Both bounds are equalities. Normalize the resulting table to one
on singletons. Its minimum over nontrivial cuts is one and its
maximum occurs at a middle size by symmetry and concavity.
Conversely any approximation between $1$ and $D$ on every
nontrivial cut has $\overline g_1\ge1$, so \eqref{average} gives
the same lower bound for $D$.
\end{proof}

\begin{corollary}[Stability at pairs]
Suppose $4\le r\le m$ and $\overline g_1>0$. In any dominated
direct sum with the prescribed singleton values furnished above,
the fraction of total singleton mass carried by placements on
fewer than $r$ distinct terminals is at most
\[
 (m-1)\frac{\overline g_2}{\overline g_1}-(2m-r-1).
\]
\end{corollary}
\begin{proof}
For $k=2$ the factor $mp_s/s$ equals
$(2m-s-1)/(m-1)$ for $s\ge3$, by subtracting the probability
that both sampled terminals miss the placement. At $s=2$ it
equals the value at three. Thus every smaller nonzero placement
costs at least $1/(m-1)$ extra per unit of mean singleton mass.
Sum and use domination on pairs and equality on singletons.
\end{proof}

\begin{remark}
Singleton tests cannot simply be replaced by nested tests.
With sites $ABCDEF$ and hidden $z$, use shared bits on $ABCz$
and $DEFz$. Elimination gives value one on all singletons,
on $ABC$, and on the six pairs within the two triples. Thus
\[
 \sum_{\{i,j\}\subseteq ABC\text{ or }DEF}g(ij)
  \ \ge\ \tfrac34\sum_i g(i)+2g(ABC)
\]
fails by $1/2$. Yet every directly placed hyperedge of size
at most four obeys it. To check this, if the support meets both
triples in $a,b$ sites, respectively, the left side is
$6-\binom{3-a}{2}-\binom{3-b}{2}$ and $a+b\le4$.
For a support in one triple the claim follows from the two
possible nontrivial sizes. Even the whole graph cone obeys the
inequality. Indeed, the right side is the length functional
of a tree joining each triple by pendant edges of length $3/4$
to its center and joining the centers by an edge of length two.
The left side separates each terminal pair by at least their tree
distance. Extend this nonexpansive map of terminal patterns to
all patterns one at a time by intersection of balls in the tree.
They meet pairwise by the triangle inequality and hence have
common intersection by the subtree property. Coordinates given
by lengths along the edges from a fixed root now give a graph
contraction in Theorem~\ref{contraction}.
\end{remark}

\section{An inequality for arbitrary overlaps}\label{overlap}

There is a second proof of \eqref{monog} which counts how often
each input label occurs. It retains a separate nonnegative term
at every sufficiently high multiplicity, even when the sets are
unrelated to terminal cuts.

\begin{theorem}\label{layers}
Let $W_1,\ldots,W_m$ be arbitrary subsets of the ground set of a
basic table $h$. Write $B_i$ for the part of $W_i$ in no other
set and $A_j$ for the labels occurring at least $j$ times. For
any integer $L\ge2$ at least the number of nonempty $B_i$,
\[
 \sum_{i=1}^m h(W_i)\ \ge\
 \sum_{i=1}^m h(B_i)+\sum_{j=L+1}^m h(A_j).
\]
\end{theorem}
\begin{proof}
First omit the last sum. Put the rows around a circle and take
two copies of the calculation. Expand each row by the chain rule
starting with $B_i$. Order its remaining labels by decreasing
clockwise distance to the next occurrence in the first copy and
decreasing backward distance to the previous occurrence in the
second. Break ties by a fixed total order and its reverse,
respectively. Pair each occurrence of a repeated label in the
first copy with the next occurrence of that label in the second.
The conditioning sets of a pair are disjoint. In fact a label in
both rows has the two relevant distances at most the length of
the intervening arc. It could precede in both orders only by
winning both tie breaks. By \eqref{posi} the sum of the two
conditional entropies is nonnegative. Every occurrence has
been used exactly once, proving the first assertion.

Suppose $m>L$. Write $U=A_{L+1}$, $X_i=W_i\cap U$,
$C_i=W_i\setminus(U\cup B_i)$, and $C=\bigcup_i C_i$.
Choose greedy increments $s$ on $U$ in decreasing order of
multiplicity. Diminishing returns gives
\[
 h(W_i)\ge s(X_i)+h(UC_iB_i)-h(U),\qquad
 \sum_i s(X_i)=Lh(U)+\sum_{j>L}h(A_j).
\]
It remains to show
\begin{equation}\label{remain}
 \sum_i h(UC_iB_i)\ge \sum_i h(B_i)+(m-L)h(U).
\end{equation}
Choose $Z\subseteq C$ minimizing $h(UZ)$. We may enlarge $U$
to $U'=UZ$ and remove $Z$ from every $C_i$. Indeed, by
submodularity the decrease of the left side in \eqref{remain}
is at least
\[
 \sum_i h(U(C_i\cap Z))-m h(U')
 \ \ge\ (m-L)(h(U)-h(U')) .
\]
For the second inequality sort the sets into multiplicity layers
using \eqref{extension} and its subadditivity. The first $L$
layers cost at least $h(U')$ each and the others equal $U$,
since every label of $Z$ occurred at most $L$ times.
This proves the reduction. Use the original notation for the
reduced sets, so $h(UY)\ge h(U)$ for all $Y\subseteq C$.

Mark $L$ rows including all those with nonempty $B_i$. Apply
the first assertion to these marked rows $UC_iB_i$. Their
exclusive parts are $B_iD_i$ where $D_i$ consists of labels
of $C_i$ occurring in just one marked row. The $D_i$ are
disjoint and their union $D$ lies in the union $R$ of the
unmarked $C_i$, since each label of $C$ occurs at least twice.
On the unmarked rows, submodularity and minimality give
\[
 \sum_{i\text{ unmarked}}\big(h(UC_i)-h(U)\big)
   \ge h(UR)-h(U)\ge h(D\mid U(R\setminus D)).
\]
Expand the last term by the chain rule on the $D_i$. Each
conditioning set is disjoint from $B_i$, so its term plus
$h(D_i\mid B_i)$ is nonnegative by \eqref{posi}. Adding to the
marked-row bound gives \eqref{remain}.
\end{proof}

To see \eqref{monog} directly, fix a terminal $t$ and use one
optimal cut $W_i$ for each pair $ti$ with $i\ne t$. For at least
three terminals, $B_i$ is a competitor for the singleton $i$ and
every $A_j$, $2\le j\le m-1$ with $m$ the number of terminals,
is a competitor for $t$. Apply Theorem~\ref{layers} locally with
$L=r-1$. If all $r$ arguments are exclusive the extra sum is
empty locally and the first assertion of the proof suffices.
Summation gives
$\sum_{i\ne t}g(ti)\ge\sum_{i\ne t}g(i)+(m-r)g(t)$,
as required.

\section{A five-site obstruction}\label{certificate}

Four quantum parties, with a fifth label purifying them, give an
important test case. Linden and Winter \cite{lw} ruled out exact
realizations of two types of extreme rays of the basic cone.
An inequality valid on the closed quantum cone must also control
limits. Berta, Fanizza and Fraser \cite{bff} obtained an
unconditional separation at five parties and proved that their
disjoint-row construction produces only basic inequalities at
four. A different possibility is to take a putative four-party
input, place many copies in a network, then apply their five-party
inequality. The next theorem rules out this strategy for the
specified inequality, including networks using arbitrary other
four-party basic inputs.

On six pure labels $ABCDXY$ consider the inequality specified by
the following two weighted lists. A coefficient applies to the
entropy of the word following it.
\begin{align}
 &25\,AB+3\,AC+8\,AD+4\,AY+20\,BC+3\,BD+4\,BX+25\,CD
           \notag\\
 &\qquad {}+2\,ABC+2\,ABD+8\,ACX\notag\\
 &\quad\ge 11\,A+23\,B+20\,C+8\,D+2\,X+2\,Y
                  +3\,CX+3\,DY+32\,XY .\label{bffineq}
\end{align}
This is the linear form of \cite[Theorem~1]{bff} with
$r-s$ in place of $|r-s|$ in that paper's notation, after
combining complements. The other sign follows by interchanging
$A,B$ and $C,D$ and $X,Y$ simultaneously.

\begin{theorem}[Five-site obstruction]\label{bff}
Inequality \eqref{bffineq} holds on every network of basic
interactions of arity at most five. It fails on the six-label
basic cone.
\end{theorem}
\begin{proof}
For the failure take the table of \cite[Sec.~2]{bff}. Each
singleton has value 3, each pair has value 4 except $XY$ of value 6,
and each triple has value 5 except $ACX,BDY$ of value 3.
Complete by symmetry. For elementary submodularity with two
conditioning labels, the default slack is two. At most one of
the two triples can be exceptional, and an exceptional pair
precludes an exceptional triple. For at most one conditioning
label the signs follow directly. These cases exhaust the tests
by complementation. The slack in \eqref{bffineq} is $-2$.

For validity we give a finite integer certificate using
Theorem~\ref{contraction}. Here are its data and the full
verification algorithm. The files \texttt{map.tsv} and
\texttt{verify.py} accompany the source.

\begin{enumerate}
\item Put the eleven positive words in the displayed order, first
word least significant bit. Run through the $2^{11}$ integers in
increasing order. Retain a bit pattern if for each pair of
positions its two bits occur at that pair of positions in some
terminal column. This is precisely the reduced domain. There
are 106 rows. In this order \texttt{map.tsv} lists the nine
integer coordinates of the map, scaled as in
\eqref{contract}. Check the ranges $[0,\beta_j]$ and all six
terminal images.
\item Index subsets of five labels by binary masks $u$ from 0 to
31, and use coordinate $\min(u,31-u)$ with coordinate zero fixed
to zero. In dimension 15 begin with the nonnegative orthant.
Impose the 40 distinct half spaces $\I(i:j\mid K)\ge0$ for
two distinct individual labels, with $K$ disjoint from them.
These define precisely the basic cone by the chain rule.

For reproducibility, upon insertion of a half space $a\ge0$
retain rays with nonnegative evaluation. For each adjacent
pair $u,v$ with $a(u)<0<a(v)$ adjoin the primitive integer ray
in the direction $a(v)u-a(u)v$. Two rays are adjacent precisely
when no third ray lies on all their common tight constraints.
Indeed these constraints define their smallest common face.
The rule exhausts new rays because an extreme ray on the
inserted hyperplane can come from the relative interior of
a face of dimension at most two. This yields 76 rays with
largest entry six. The program uses arbitrary precision integers
in this step.
\item For each five-element subset of the 106 patterns, order
it increasingly. Form a 15-coordinate coefficient vector by
adding $\alpha_i$ at the cut of each positive bit. For each
negative column sort its five values
$x_{(1)}\ge\cdots\ge x_{(5)}$ and subtract
$x_{(j)}-x_{(j+1)}$ at the cut of the first $j$ positions for
$j=1,\ldots,4$. Ignore the zero coordinate. Take its dot product
with every ray. All are nonnegative. This step uses signed
64-bit integers. Even the sum of absolute contributions to
each dot product is bounded by $6(\sum_i\alpha_i+\sum_j\beta_j)$.
\end{enumerate}

There are $\binom{106}{5}=101\,340\,876$ subsets, hence
$7\,701\,906\,576$ dot products. The ordering is immaterial
because the ray list is closed under permutations. A repeated
pattern merges the corresponding labels of a basic table.
Pad with dummy labels at distinct unused patterns to reduce
such cases and all smaller arities to the same check. This
proves \eqref{contract}.
\end{proof}

The integer map was found by adding violated local constraints
to a linear program. The proof uses only the displayed lists,
the map and the finite checks. No bound on network size and
no assertion about convergence of the search algorithm enters.

\section{Further questions}

The two descriptions of elimination suggest different next
problems. The conditional profile gives a complete quotient by
the subspace of tables with one trivial label. Prescribing two
overlapping profiles at once asks for compatibility of the
coherences in the proof of Theorem~\ref{profileT}. A description
of this second projection could detect constraints invisible
at a single site.

Theorem~\ref{contraction} gives a separate question. Can a
contraction for the five-party inequality be chosen to work
simultaneously for all quantum tables and all five-label basic
tables? Theorem~\ref{bff} handles the latter collection alone.
An obstruction to a simultaneous contraction has a finite
network witness. Such a witness would give an inequality
on the five-label input, provided the other local resources
are quantum and the resulting violation persists on that input.

Finally the singleton theorem leaves open which families of
nonsingleton cuts admit a comparable local description.
One can ask for the smallest class of networks on which it is
sufficient to test a prescribed family. The shared-bit example
in Section~\ref{single} already distinguishes direct placement
from one hidden site.

\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}